\documentclass[11pt,letterpaper]{article}
\usepackage{lmodern}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[colorlinks=true]{hyperref}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{mathrsfs}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false,pdftitle={Boundary Laws for Luce Rankings},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Pp}{\mathbb P}

\newcommand{\one}{\mathbf 1}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\Exp}{\operatorname{Exp}}

\newcommand{\dd}{\,d}

\newcommand{\calD}{\mathcal D}

\title{Boundary Laws for Luce Rankings}
\author{Christopher D. Long}
\date{1 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
A Luce ranking is generated by ordering independent exponential clocks with prescribed positive rates. This paper gives exact finite identities for the top of the ranking and sharp limiting laws for the bottom. We restate the known exact top-window total-variation identity and make explicit the one-sided relative defect. Counterexamples show why bounds based only on individual weights or on the mean number of collisions need additional hypotheses; we give a sharp small-atom criterion at positive finite collision mean using the unequal-birthday theorem of Camarri and Pitman. For countably many clocks, the paper identifies the coordinatewise limiting bottom-window subprobability law and computes its missing mass exactly as a terminal leakage event. On the natural coupling, all bottom labels and clock heights also converge jointly after adjoining an escape point to the label space. A vanishing-block construction also shows why permuton convergence alone cannot control microscopic cycle statistics.
\end{abstract}
\tableofcontents
\section{Introduction and relation to prior work}
Chatterjee, Diaconis, and Kim~\cite{CDK2024} study the top and bottom
cards of Luce rankings. The exact top-window total-variation identity
below appears in the proof of Theorem~3.2 and Remark~3.6(b) of the authors' preprint~\cite[pp.~9--11]{CDKPreprint};
we reproduce it as an input, not as a new result. The relative-defect
formula makes explicit the maximization in their proof of Theorem~3.1.
Their Theorem~4.2~\cite[pp.~12--13]{CDKPreprint} gives the bottom-window tightness criterion and limiting
integral for increasing rate sequences. Our terminal-leakage identity
computes the entire subprobability mass, including the defective case,
for arbitrary positive rate sequences. Theorem~\ref{thm:joint-escape}
also identifies the surviving labels, the escaped coordinates, and the
heights at which escape occurs on one probability space. The vanishing-block construction
explains why a permuton limit alone does not settle the fixed-point
question raised in~\cite[Section~5.2]{BCD2026}.

Section~\ref{sec:birthday-correction} supplies counterexamples to the
hypotheses of Theorems~3.1 and~3.2 as stated in the preprint~\cite[p.~8]{CDKPreprint} of the published paper~\cite{CDK2024}. We give corrected hypotheses and use the unequal-birthday limits already cited in their Remark~3.6(a) to obtain a necessary and sufficient small-atom condition at positive finite collision mean.

For rates sampled afresh from a Luce permuton, an independent Poisson-spacings coupling identifies the limiting bottom ranks near regularly varying zeros~\cite{LongBottom}. The joint escape theorem here treats the finite restrictions of a single fixed rate sequence.

\section{Exponential-race input}
\subsection{The exponential race}
Let \(\theta_1,\ldots,\theta_n>0\), and let \(X_i\sim\Exp(\theta_i)\) be independent.  For distinct labels \(i_1,\ldots,i_n\),
\[
\Pp(X_{i_1}<\cdots<X_{i_n})
= \prod_{r=1}^n
 \frac{\theta_{i_r}}{\theta_{i_r}+\theta_{i_{r+1}}+\cdots+\theta_{i_n}}.
\]
This is the standard exponential race identity and follows from the memoryless property.


\section{A microscopic obstruction}

\begin{proposition}[Vanishing-block implantation]\label{prop:implantation}
Let $m_n\to\infty$ with $m_n=o(n)$, and let $\pi_n\in S_{m_n}$ be arbitrary.
There are Luce weights $\theta_{n,1},\ldots,\theta_{n,n}$ such that
\[
        \Pp\bigl(\sigma_n(i)=\pi_n(i)
        \text{ for every }1\le i\le m_n\bigr)\longrightarrow1,
\]
while the step profiles
\[
        f_n(x)=\theta_{n,\lceil nx\rceil},\qquad 0<x\le1,
\]
converge almost everywhere to the constant profile $f\equiv1$.  Consequently,
$\sigma_n$ has the uniform permuton limit,
but its cycle structure on $m_n=o(n)$ prescribed labels can be chosen
arbitrarily.
\end{proposition}

\begin{proof}
Write $\tau_r=\pi_n^{-1}(r)$, $1\le r\le m_n$, and choose $R_n$ so that
$R_n/n\to\infty$.  Set
\[
        \theta_{n,\tau_r}=R_n^{m_n-r+1},
        \qquad 1\le r\le m_n,
        \qquad
        \theta_{n,i}=1,
        \quad i>m_n.
\]
Let $X_{n,i}\sim\Exp(\theta_{n,i})$ be independent, and let
$Y_n=\min_{i>m_n}X_{n,i}\sim\Exp(n-m_n)$.  For $1\le r<m_n$,
\[
        \Pp(X_{n,\tau_r}\ge X_{n,\tau_{r+1}})
        =\frac1{R_n+1},
\]
while
\[
        \Pp(X_{n,\tau_{m_n}}\ge Y_n)
        =\frac{n-m_n}{R_n+n-m_n}.
\]
A union bound therefore gives
\[
\begin{aligned}
&\Pp\bigl(X_{n,\tau_1}<\cdots<X_{n,\tau_{m_n}}<Y_n\bigr)\\
&\qquad\ge1-\frac{m_n-1}{R_n+1}
        -\frac{n-m_n}{R_n+n-m_n}\longrightarrow1,
\end{aligned}
\]
because $n/R_n\to0$ and
$m_n/R_n=(m_n/n)(n/R_n)\to0$.
On this event, the first $m_n$ labels in the Luce draw order are
$\tau_1,\ldots,\tau_{m_n}$, so
$\sigma_n(\tau_r)=r=\pi_n(\tau_r)$ for every $r$.

For every fixed $x>0$, the index $\lceil nx\rceil$ exceeds $m_n$ for all
large $n$, and hence $f_n(x)=1$.  Thus $f_n\to1$ almost everywhere.  On the
high-probability event above, the remaining $n-m_n$ labels all have equal
weight and therefore appear in a uniformly random order after the implanted
block.  The implanted points carry permuton mass $m_n/n=o(1)$, while a uniform
permutation of the remaining labels has the uniform permuton limit.  Hence the
whole permutation has the uniform permuton limit.  The final assertion follows
by prescribing the cycle decomposition of $\pi_n$.
More explicitly, put $\varepsilon_n=m_n/n$. On the successful event,
the background ranks, after affine rescaling by
$(x,y)\mapsto(\varepsilon_n+(1-\varepsilon_n)x,
\varepsilon_n+(1-\varepsilon_n)y)$, have the law of a uniform
permutation on $n-m_n$ labels. This remains true conditional on success,
by symmetry of the equal-rate background clocks. For any test function
bounded by one and 1-Lipschitz in the $\ell^1$ metric, deleting the
implanted mass and undoing this affine rescaling changes its integral
by at most $4\varepsilon_n$. The remaining empirical measure converges
to the uniform permuton; see also~\cite[Section~3.3]{BFW2026}.

\end{proof}

\section{Top windows: exact boundary identities}
Throughout, $\|P-Q\|_{\TV}=\frac12\sum_x|P(x)-Q(x)|$ for
probability measures on a countable space. We take $1\leq k\leq n$.

Normalize \(\sum_i\theta_i=1\).  Let \(P_k\) be the law of the first
\(k\) labels under Luce sampling without replacement, and let \(Q_k\) be the
product law of \(k\) independent draws from \([n]\) with probabilities
\(\theta_i\).  Define
\[
 \calD_k=\{(i_1,\ldots,i_k)\in[n]^k:
 i_1,\ldots,i_k\text{ are pairwise distinct}\}
\]
and
\[
 e_k(\theta_1,\ldots,\theta_n)
 =\sum_{1\le j_1<\cdots<j_k\le n}
 \theta_{j_1}\cdots\theta_{j_k}.
\]

\begin{theorem}[Exact top-window total variation]\label{thm:top-tv}
For every \(k\le n\),
\[
        \|P_k-Q_k\|_{\TV}
        =Q_k(\calD_k^c)
        =1-k!e_k(\theta_1,\ldots,\theta_n).
\]
\end{theorem}

\begin{proof}
The measure \(P_k\) is supported on \(\calD_k\).  If \(i=(i_1,\ldots,i_k)\in\calD_k\), then
\[
        P_k(i)=\prod_{r=1}^k
        \frac{\theta_{i_r}}{1-\theta_{i_1}-\cdots-\theta_{i_{r-1}}},
\]
with the empty sum equal to zero.  Hence \(P_k(i)\ge Q_k(i)\) on \(\calD_k\), while \(P_k(i)=0\) on
\(\calD_k^c\).  The positive and negative parts therefore have equal mass, and
\[
\begin{aligned}
2\|P_k-Q_k\|_{\TV}
 &=\sum_{i\in\calD_k}(P_k(i)-Q_k(i))
   +\sum_{i\notin\calD_k}Q_k(i)\\
 &=2Q_k(\calD_k^c).
\end{aligned}
\]
Thus $\|P_k-Q_k\|_{\TV}=1-Q_k(\calD_k)$.
Finally,
\[
        Q_k(\calD_k)=\sum_{\{j_1,\ldots,j_k\}}
        k!\theta_{j_1}\cdots\theta_{j_k}=k!e_k(\theta_1,\ldots,\theta_n).
\]
\end{proof}

Define the one-sided relative defect
\[
 d_\infty^+(P_k,Q_k)
 =\left\|1-\frac{\dd(Q_k|_{\calD_k})}{\dd P_k}
 \right\|_{L^\infty(P_k)}
 =\max_{i\in\calD_k}
 \left(1-\frac{Q_k(i)}{P_k(i)}\right).
\]
This is not a metric.  Let
\(\theta_{(1)}\ge\cdots\ge\theta_{(n)}\) be the decreasing rearrangement.

\begin{theorem}[Exact one-sided relative $L^\infty$ defect]
\label{thm:dinfty}
For \(k\le n\),
\[
        d_\infty^+(P_k,Q_k)
        =1-\prod_{r=1}^{k-1}
        \left(1-\sum_{j=1}^r\theta_{(j)}\right),
\]
where the empty product is one when $k=1$.
\end{theorem}

\begin{proof}
For \(i=(i_1,\ldots,i_k)\in\calD_k\),
One ordering, namely decreasing order of the largest $k-1$ weights,
realizes every prefix maximum simultaneously; separate maximization
of unrelated factors is not being assumed.

\[
        \frac{Q_k(i)}{P_k(i)}
        =\prod_{r=1}^{k-1}
        \left(1-\sum_{j=1}^r\theta_{i_j}\right).
\]
For every \(r\), \(\sum_{j=1}^r\theta_{i_j}\le \sum_{j=1}^r\theta_{(j)}\).  Since each factor \(1-x\) is decreasing in \(x\), the product is minimized by taking the first \(k-1\) selected weights to be \(\theta_{(1)},\ldots,\theta_{(k-1)}\).  The final selected label does not enter the product.  This proves the formula.
\end{proof}

\begin{corollary}[Birthday transfer]\label{cor:birthday}
Let \(\xi_1,\ldots,\xi_k\) be independent with law \(\theta\), and let
\[
        W_k=\sum_{1\le r<s\le k}\one_{\{\xi_r=\xi_s\}}.
\]
Then
\[
        \|P_k-Q_k\|_{\TV}=\Pp(W_k\ge1).
\]
Consequently, every asymptotic estimate for the no-collision probability
$\Pp(W_k=0)$, equivalently for the collision probability $\Pp(W_k\ge1)$,
transfers immediately to the top-window total-variation distance.
\end{corollary}

\begin{proof}
Under \(Q_k\), the event \(\{W_k=0\}\) is precisely \(\calD_k\).  Hence
\[
        Q_k(W_k=0)=Q_k(\calD_k)=k!e_k(\theta_1,\ldots,\theta_n).
\]
Theorem \ref{thm:top-tv} therefore gives
\[
        \|P_k-Q_k\|_{\TV}=1-Q_k(\calD_k)=Q_k(W_k\ge1),
\]
which is the claimed identity.
\end{proof}

\section{Bottom windows and terminal leakage}

Let \((\theta_i)_{i\ge1}\) be positive rates and let \(X_i\sim\Exp(\theta_i)\) be independent.  Define
\[
        f(x)=\sum_{i=1}^{\infty}e^{-\theta_i x},
        \qquad
        x_0=\inf\{x:f(x)<\infty\}.
\]
The function $f$ is nonincreasing.  For a finite set $A\subset\mathbb N$ and
$x>0$, define
\[
 \prod_{i\notin A}(1-e^{-\theta_i x})
 :=\lim_{N\to\infty}
 \prod_{\substack{i\le N\\i\notin A}}(1-e^{-\theta_i x}).
\]
The limit always exists.  It is positive exactly when
$\sum_{i\notin A}e^{-\theta_i x}<\infty$, and otherwise it equals zero.  Indeed,
for $u_i=e^{-\theta_i x}\in(0,1)$, the partial products are decreasing, and
$\log(1-u_i)\sim-u_i$ once $u_i\to0$; if $u_i$ does not tend to zero, the
product plainly vanishes.

For distinct \(a_1,\ldots,a_k\), define
\[
\begin{aligned}
\mu_k(a_1,\ldots,a_k)
  :=& \int_{x_1>\cdots>x_k>0}
     \prod_{j=1}^k \theta_{a_j}e^{-\theta_{a_j}x_j}
     \prod_{i\notin\{a_1,\ldots,a_k\}}
       (1-e^{-\theta_i x_k})
     \dd x_1\cdots\dd x_k .
\end{aligned}
\]
The following finite-volume statement identifies $\mu_k$ as an actual limiting
subprobability law rather than only a formal candidate.

\begin{proposition}[Finite bottom-window convergence]
\label{prop:finite-bottom-convergence}
For $N\ge\max_j a_j$, let
$\mu_k^{(N)}(a_1,\ldots,a_k)$ be the probability that the $k$ largest values
among $X_1,\ldots,X_N$, listed in decreasing order, have labels
$a_1,\ldots,a_k$.  Then, for every fixed ordered distinct tuple,
\[
        \mu_k^{(N)}(a_1,\ldots,a_k)
        \longrightarrow\mu_k(a_1,\ldots,a_k).
\]
Thus $\mu_k$ is the coordinatewise limit of the finite bottom-window laws.
\end{proposition}

\begin{proof}
For $N\ge\max_j a_j$,
\begin{align*}
\mu_k^{(N)}(a_1,\ldots,a_k)
=&\int_{x_1>\cdots>x_k>0}
 \prod_{j=1}^k\theta_{a_j}e^{-\theta_{a_j}x_j}\\
&\quad\times
 \prod_{\substack{1\le i\le N\\i\notin\{a_1,\ldots,a_k\}}}
 (1-e^{-\theta_i x_k})
 \dd x_1\cdots\dd x_k.
\end{align*}
The finite products decrease pointwise to the defining infinite product and are
bounded by one.  The remaining factor is the joint density of the specified
independent clocks and is integrable over the chamber.  Dominated convergence
proves the assertion.
\end{proof}

\begin{theorem}[Terminal leakage]\label{thm:leakage}
Assume \(x_0<\infty\).  Let
\[
        N_0=\sum_{i=1}^{\infty}\one_{\{X_i>x_0\}}.
\]
Then
\[
        \sum_{a_1,\ldots,a_k}^{*}\mu_k(a_1,\ldots,a_k)
        =\Pp(N_0\ge k),
\]
where \(\sum^*\) denotes summation over distinct ordered \(k\)-tuples.  In
particular, if \(f(x_0)=\infty\), then the mass is one.  If
\(f(x_0)<\infty\), the escaped mass is \(\Pp(N_0<k)>0\), so the limiting law
is strictly defective.
\end{theorem}

\begin{proof}

The Borel--Cantelli statements used here are the two lemmas in
\cite[Section~2.3]{Durrett2019}. Summation of the tuple integrals below
is justified by Tonelli's theorem, since all their integrands are
nonnegative; see~\cite[Section~1.7]{Durrett2019}.
For every \(x>x_0\), \(f(x)<\infty\).  Hence
\[
        \sum_i \Pp(X_i>x)=\sum_i e^{-\theta_i x}<\infty,
\]
so Borel--Cantelli implies that only finitely many of the events
\(\{X_i>x\}\) occur almost surely.  Applying this with
\(x=x_0+1/m\), \(m\ge1\), shows that the point set
\(\{X_i:X_i>x_0\}\) is locally finite in \((x_0,\infty)\).  Thus its
largest, second largest, and subsequent points are well-defined whenever
\(N_0\ge k\); possible accumulation can occur only at the endpoint \(x_0\),
not above it.  If \(x_0=0\), then \(N_0=\infty\) almost surely, since
\(X_i>0\) almost surely for every \(i\), and the same argument applies with
boundary \(x_k=0\).

For a fixed ordered distinct \(k\)-tuple \(a=(a_1,\ldots,a_k)\), the event that
the largest \(k\) clock values above \(x_0\), equivalently the ordered
bottom-window labels, are \(a_1,\ldots,a_k\) and have heights in
\(\dd x_1\cdots\dd x_k\), with \(x_1>\cdots>x_k>x_0\), has density
\[
     \prod_{j=1}^k \theta_{a_j}e^{-\theta_{a_j}x_j}
     \prod_{i\notin\{a_1,\ldots,a_k\}}(1-e^{-\theta_i x_k}).
\]
The first factor fixes the specified heights and the product says that every other variable is below \(x_k\).  Conversely, if this density contributes with \(x_k>x_0\), then these are exactly the largest \(k\) clock values above \(x_0\).  If \(x_k<x_0\), the infinite product is zero because \(f(x_k)=\infty\).  The hyperplane \(x_k=x_0\) has Lebesgue measure zero.  Therefore integrating and summing over all ordered distinct \(a\)'s partitions the event \(\{N_0\ge k\}\), giving the identity.

If \(f(x_0)=\infty\), then \(\sum_i\Pp(X_i>x_0)=\infty\), so
independence and the second Borel--Cantelli lemma imply \(N_0=\infty\) almost
surely.  If \(f(x_0)<\infty\), then necessarily $x_0>0$, and $N_0$ is a
finite Poisson-binomial variable with parameters $e^{-\theta_i x_0}$.  Since
these parameters are all strictly less than one and have finite sum,
\[
        \Pp(N_0=0)=\prod_{i=1}^\infty
        (1-e^{-\theta_i x_0})>0.
\]
Hence $\Pp(N_0<k)>0$.
\end{proof}

\begin{remark}[Complete leakage when $x_0=\infty$]
If $x_0=\infty$, then $f(x)=\infty$ for every finite $x$.  The infinite
product in the definition of $\mu_k$ therefore vanishes for every point of the
integration chamber, so $\mu_k\equiv0$.  In this case all finite-label
coordinate mass escapes.
\end{remark}

\begin{remark}
If $x_0=0$, all clocks are positive and $N_0=\infty$ almost surely,
so there is no leakage. If $0<x_0<\infty$, leakage is exactly
$\Pp(N_0<k)$ and vanishes precisely when $f(x_0)=\infty$.
If $x_0=\infty$, every finite-label limiting mass is zero.
\end{remark}

\begin{corollary}[A log-log phase diagram]\label{cor:loglog}
Suppose, as $i\to\infty$,
\[
        \theta_i=\beta\log i+\alpha\log\log i+O(1),
        \qquad \beta>0.
\]
Then \(x_0=1/\beta\), and the bottom fixed-window law is non-defective if and only if \(\alpha\le\beta\).
\end{corollary}

\begin{proof}
For large \(i\),
\[
        e^{-\theta_i x}\asymp i^{-\beta x}(\log i)^{-\alpha x}.
\]
Thus \(\sum_i e^{-\theta_i x}\) converges for \(x>1/\beta\) and diverges for \(x<1/\beta\), so \(x_0=1/\beta\).  At \(x_0\),
\[
        f(x_0)\asymp \sum_i\frac{1}{i(\log i)^{\alpha/\beta}},
\]
which diverges exactly when \(\alpha/\beta\le1\).  Apply Theorem \ref{thm:leakage}.
For completeness, the integral test and the substitution $u=\log x$
reduce $\int_e^\infty dx/[x(\log x)^p]$ to
$\int_1^\infty u^{-p}\,du$, finite exactly for $p>1$.
The infinite-product criterion needed above was proved directly from
$\log(1-u)\sim-u$, so it requires no additional external input.

\end{proof}


\section{A joint limit for retained and escaping labels}

\begin{theorem}[Joint bottom labels and heights]
\label{thm:joint-escape}
Use the first $N$ clocks of a single independent sequence
$(X_i)_{i\ge1}$. Denote its $r$th largest height by $T_{N,r}$ and its
label by $I_{N,r}$. Give $\mathbb N\cup\{\infty\}$ the topology in which a
sequence of labels converges to $\infty$ if it eventually leaves every
finite set. If $x_0<\infty$, let $(I_r,T_r)$ list the labels and heights
above $x_0$ in decreasing order, and set $(I_r,T_r)=(\infty,x_0)$
for $r>N_0$. If $x_0=\infty$, set $(I_r,T_r)=(\infty,\infty)$ for all
$r$. Almost surely, simultaneously for every $r\ge1$,
\[
 (I_{N,r},T_{N,r})\longrightarrow(I_r,T_r).
\]
Whenever $I_r$ is finite the pair is eventually equal to the limit.
In particular, the first $k$ coordinates have exactly $\min(k,N_0)$
retained labels when $x_0<\infty$.
\end{theorem}

\begin{proof}
Work on the event of distinct clock values. For each positive rational
$t$ below $x_0$, infinitely many clocks exceed $t$ almost surely by
independence and Borel--Cantelli. For each rational $t>x_0$ only finitely
many exceed $t$. These properties hold simultaneously. When $x_0$ is
finite, no clock equals $x_0$ almost surely. Each ranked point above
$x_0$ has only finitely many points above it and hence stabilizes at its
true rank as soon as all their labels and its own have appeared.

Suppose $x_0<\infty$ and $r>N_0$. Then $x_0>0$ and $T_{N,r}\le x_0$ for all $N\ge r$. For every rational $0<t<x_0$,
eventually there are at least $r$ observed clocks above $t$, so
$T_{N,r}\to x_0$. A fixed label above $x_0$ eventually occupies its
permanent rank at most $N_0$. Every fixed label below $x_0$ is eventually
below the $r$th height. Hence $I_{N,r}$ escapes. If $x_0=\infty$, the
same argument below every finite rational threshold gives
$T_{N,r}\to\infty$, and it eventually exceeds the maximum clock value
in each fixed finite set of labels. Countable intersection completes the
joint assertion.
\end{proof}

\section{Hypotheses for birthday and relative-defect bounds}
\label{sec:birthday-correction}

The following examples distinguish the exact identities from asymptotic
or exponential bounds. They concern the statements as printed in
\cite[p.~8, Theorems~3.1--3.2]{CDKPreprint}. Remark~3.6(a) on p.~11 points to Camarri and Pitman~\cite{CamarriPitman} for other possible limits.

For completeness, the direction of majorization in Remark~3.6(b) of~\cite[p.~11]{CDKPreprint} can be read directly from its exact identity. The distance
$1-k!e_k(\theta)$ is Schur-convex and is minimized at the uniform
weights, as the authors state for the minimum. Indeed, averaging any pair
$a,b$ with its sum fixed increases $ab$. In $e_k$, the only term depending
on this product is $ab\,e_{k-2}$ of the remaining weights, with
nonnegative coefficient for $k\ge2$. Pairwise averaging towards equality
therefore decreases the distance, giving the stated direction by the
pairwise-transfer characterization of majorization. For $k=1$ the
distance is identically zero.

\begin{proposition}[Individual weights do not bound prefix sums]
The assumption $\max_i\theta_i\leq1/2$ alone does not imply
\[
 d_\infty^+(P_k,Q_k)\leq
 1-\exp\!\left\{-2\sum_{j=1}^{k-1}(k-j)\theta_{(j)}\right\}.
\]
For $n=k=3$ and $(\theta_1,\theta_2,\theta_3)=(49,49,2)/100$,
the exact defect is $4949/5000$, whereas the proposed upper bound is
$1-e^{-147/50}<4949/5000$.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:dinfty} gives
$1-(51/100)(2/100)=4949/5000$. The asserted bound would require
$e^{-147/50}\leq51/5000$. Instead,
$e^{-147/50}>e^{-3}>1/27>51/5000$, using $e<3$.
The inequality $\log(1-x)\geq-2x$ applies only to $x\leq1/2$;
individual weights at most $1/2$ do not ensure this for their prefixes.
\end{proof}

\begin{proposition}[A valid prefix bound]
Put $s_r=\sum_{j=1}^r\theta_{(j)}$ and
$S=\sum_{r=1}^{k-1}s_r$. If $k\geq2$ and $c=s_{k-1}<1$, then
\[
 1-e^{-S}\leq d_\infty^+(P_k,Q_k)
 \leq1-e^{-S/(1-c)}.
\]
In particular the exponent $2S$ gives a valid upper bound whenever
$s_{k-1}\leq1/2$. For $k=1$ the defect is zero.
\end{proposition}
\begin{proof}
For $0\leq x\leq c$, integration of $1/(1-t)$ gives
$-x/(1-c)\leq\log(1-x)\leq-x$.
Sum over the prefixes and use Theorem~\ref{thm:dinfty}.
\end{proof}

\begin{proposition}[A bounded collision mean does not suffice]
There exist positive probability arrays and $k_n\to\infty$ such that
\[
 \binom{k_n}{2}\sum_{i=1}^n\theta_{n,i}^2\longrightarrow\tfrac12,
 \qquad
 \|P_{k_n}-Q_{k_n}\|_{\TV}\longrightarrow1-2/e
 \ne1-e^{-1/2}.
\]
\end{proposition}
\begin{proof}
Take $k=k_n=\lfloor n^{1/3}\rfloor$, for $n$ large, and
$\theta_{n,1}=1/k$,
$\theta_{n,i}=(1-1/k)/(n-1)$ for $i\geq2$.
The collision mean tends to $1/2$, since $k^2/n\to0$.
The number $H_n$ of product draws of label 1 has law
$\operatorname{Bin}(k,1/k)$, so $\Pp(H_n\leq1)\to2/e$.
The probability of a collision among the other labels is at most
$\binom{k}{2}(1-1/k)^2/(n-1)=o(1)$ by a union bound.
Thus the no-collision probability tends to $2/e$ and
Theorem~\ref{thm:top-tv} proves the result.
\end{proof}

\begin{proposition}[Quantitative birthday transfer]
\label{prop:quantitative-birthday}
Let $k\geq2$, $s_j=\sum_i\theta_i^j$, and
$\lambda=\binom{k}{2}s_2$. Then
\[
 \left|\|P_k-Q_k\|_{\TV}-(1-e^{-\lambda})\right|
 \leq\min\{1,\lambda^{-1}\}\binom{k}{2}
 \left[(2k-3)s_2^2+2(k-2)s_3\right].
\]
Consequently, if $k_n\to\infty$, $\lambda_n\to\lambda<\infty$,
and $k_n\max_i\theta_{n,i}\to0$, then
$\|P_{k_n}-Q_{k_n}\|_{\TV}\to1-e^{-\lambda}$.
\end{proposition}
\begin{proof}
Apply the zero-count bound in
\cite[Theorem~1]{AGG1989} to the collision indicators
$X_{rs}=\one_{\{\xi_r=\xi_s\}}$, $r<s$. A dependency neighborhood
consists of pairs sharing at least one draw index and has $2k-3$
members, including itself. Hence
$b_1=\binom{k}{2}(2k-3)s_2^2$ and
$b_2=\binom{k}{2}2(k-2)s_3$, while $b_3=0$.
The bound for $\Pp(\sum X_{rs}=0)$ and
Corollary~\ref{cor:birthday} give the displayed inequality.
For the limit, $k_n^2s_2=O(1)$ makes $b_1=O(1/k_n)$, and
$s_3\leq(\max_i\theta_{n,i})s_2$ makes $b_2=o(1)$.
This is a standard local-dependence application, included to state the
missing small-atom hypothesis explicitly.
\end{proof}

\begin{corollary}[Sharp birthday criterion at positive finite collision mean]
\label{cor:sharp-birthday}
Suppose $k_n\to\infty$ and $\lambda_n=\binom{k_n}{2}\sum_i\theta_{n,i}^2
\to\lambda\in(0,\infty)$. Then
\[
 \|P_{k_n}-Q_{k_n}\|_{\TV}\longrightarrow1-e^{-\lambda}
 \quad\Longleftrightarrow\quad k_n\max_i\theta_{n,i}\to0.
\]
More generally, along any subsequence on which $k_n\theta_{n,(i)}\to b_i$
for every $i$ (using decreasing order and zero padding), the limiting
no-collision probability is
\[
 \exp\!\left(-\lambda+\frac12\sum_i b_i^2\right)
 \prod_i(1+b_i)e^{-b_i}.
\]
\end{corollary}
\begin{proof}
Write $s_n=(\sum_i\theta_{n,i}^2)^{1/2}$. Then
$k_n s_n\to\sqrt{2\lambda}$ and $\max_i\theta_{n,i}\le s_n\to0$.
Theorem~4(i) of Camarri and Pitman~\cite{CamarriPitman} applies to the
first repeat time of the i.i.d.\ draws with normalized weights
$\theta_{n,(i)}/s_n\to b_i/\sqrt{2\lambda}$. Evaluating their continuous
survival function at $\sqrt{2\lambda}$ gives the displayed formula
(the possible one-draw indexing difference vanishes after scaling).
Fatou's lemma gives $\sum_i b_i^2\le2\lambda$. The logarithm of the
ratio to $e^{-\lambda}$ is
$\sum_i(\log(1+b_i)-b_i+b_i^2/2)$. These terms are nonnegative and
strictly positive for $b_i>0$, as differentiation shows. The sum is
finite since each term is bounded by $b_i^2/2$. If the maximal scaled
weight fails to vanish, a diagonal subsequence with $b_1>0$ exists,
giving a strictly larger no-collision probability. The converse follows
from Proposition~\ref{prop:quantitative-birthday} and the exact transfer.
\end{proof}

\end{document}